\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=1in]{geometry}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\usepackage[unicode,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\intr}{\operatorname{int}}

\newcommand{\vertset}{\operatorname{vert}}
\newcommand{\hols}{\operatorname{hol}_{\triangle}}
\PaperTitle{Explicit lower bounds for vertices of hollow simplicial lattice polytopes}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{31 October 2026}
\hypersetup{pdftitle={Explicit lower bounds for vertices of hollow simplicial lattice polytopes},pdfauthor={Robert Barritz},pdfsubject={Candidate preprint, Version 1, 31 October 2026}}
\begin{document}
\PaperTitleBlock
\begin{abstract}
We record explicit hollow simplicial lattice polytopes with 7, 11, 16 and 22
vertices in dimensions 3, 4, 5 and 6, respectively. Exact facet enumeration
and complete coordinate-box lattice-point tests verify these finite inputs.
A denominator-two affine free sum combines blocks while preserving hollowness,
simpliciality and an interior half-lattice point. Consequently
$\hols(\Z^d)\ge22\lfloor d/6\rfloor+c_{d\bmod6}$, where
$(c_0,\ldots,c_5)=(0,2,4,7,11,16)$, and
$\liminf_{d\to\infty}\hols(\Z^d)/d\ge11/3$.
The composition lemma is a short consequence of the affine free-sum framework
of Beck--Jayawant--McAllister; the quantitative application and explicit
certified blocks are the subject of this note. The displayed coefficient
is the ratio of a particular certified block found in a short exploratory
search, not a proposed optimal constant. No superlinear growth or preservation
of affine general position is claimed.
\end{abstract}
\PaperAssuranceStatus{The principal conclusions are provisional candidate
results. Their finite inputs have complete exact facet enumerations,
lattice-point censuses and anchor checks, including an independently written
integer-arithmetic verification. The general arguments have conventional
written proofs and AI examination, but have not received full mechanical
verification or qualified human examination. They therefore have not met the
verification threshold for established status. No human mathematical
examination is documented.}

\section{Explicit blocks and the lower bound}

A lattice $d$-polytope is a full-dimensional polytope in $\R^d$ with vertices
in $\Z^d$. It is \emph{hollow} if its ordinary interior contains no lattice
point and \emph{simplicial} if each facet is a simplex. A \emph{half-lattice
point} is a point of $\tfrac12\Z^d$. Write
$H(d)=\hols(\Z^d)$ for the largest number of vertices in this class.
The restricted vertex problem was posed by Arun--Dillon, who give
$2d\le H(d)\le2^d$ \cite{AD}. The unrestricted hollow class has no
corresponding finite vertex bound in dimensions at least three
\cite[Observation 2.1]{AD}.

The finite inputs here are hollow simplicial blocks with interior
half-lattice points. Such a point is necessarily nonintegral. The blocks
combine by an affine free sum whose refined lattice has two cosets:
a hypothetical interior integer point would force an interior integer point
in one factor. This is a routine application of the framework in
\cite[Section 5]{BJM}. Repeating a six-dimensional block with 22 vertices
therefore gives a lower linear coefficient $11/3$, above the displayed
coefficient $2$ in \cite{AD}. This improves a lower bound; it does not
determine the growth order of $H$. The reusable deduction is the
composition and the resulting superadditivity of the half-anchored extremal
function; $22/6$ is the efficiency of the retained six-dimensional input.

\begin{theorem}\label{thm:bound}
For every integer $d\ge1$, put $d=6k+r$, where $0\le r\le5$. Then
\[
 H(d)\ \ge\ 22k+c_r,\qquad
 (c_0,c_1,c_2,c_3,c_4,c_5)=(0,2,4,7,11,16).
\]
Consequently $H(d)\ge 11d/3-4$ for every $d\ge1$, and
\[
 \liminf_{d\to\infty}\frac{H(d)}d\ge\frac{11}{3}.
\]
\end{theorem}

We separate the finite input from the composition argument. This makes clear
which assertions depend on computation.

\begin{lemma}[Exact finite blocks]\label{lem:blocks}
There are hollow simplicial lattice polytopes $P_j$ of dimension $j$ for
$j=3,4,5,6$ with the following data. In the last column $a_j$ is a strictly
interior half-lattice point.
\[
\begin{array}{c|r|r|r|l}
j&|\vertset(P_j)|&\text{facets}&\text{box points tested}&2a_j\\ \hline
3&7&10&27&(2,1,2)\\
4&11&25&256&(1,1,3,3)\\
5&16&70&1024&(2,1,2,3,4)\\
6&22&242&4096&(1,3,3,5,2,2)
\end{array}
\]
The three-dimensional coordinates lie in $[0,2]^3$ and the other coordinates
in $[0,3]^j$. These counts are lower-bound witnesses, not optimality claims.
\end{lemma}

\begin{proof}[Proof by exact finite computation]
The six-dimensional vertex list is displayed in Appendix~\ref{app:block}.
All four lists and complete supporting inequalities are supplied with the
verification report. Full dimension is checked by exact rank. For each block,
enumerate every $j$-subset of the input points, compute an exact normal to
its affine span when its rank is $j-1$, and test every input point against
the resulting hyperplane. Retain and deduplicate precisely the supporting
hyperplanes. Every facet contains $j$ affinely independent input points,
so this procedure finds every facet. The numbers of subsets tested are
$35,330,4368,74613$, respectively.

Each resulting facet contains exactly $j$ input points of affine rank
$j-1$. Thus all facets are simplices. Every input point is verified extreme
by a linear objective that uniquely exposes it. Testing every integer point
in the stated coordinate box against every facet inequality finds no point
satisfying all inequalities strictly. Since each polytope is contained in
that box, this proves hollowness once the complete facet list is known.

Finally, for each primitive integer facet inequality $u\cdot x\le b$, test
$2b-u\cdot(2a_j)>0$. The minimum doubled slack is one in each block.
This proves that the displayed half-lattice anchors are strictly interior.
An independent checker recomputes the facets using integer elimination
rather than importing the discovery hull routine; it also checks unique
exposure, all box points, anchor slacks and ridge incidences. The report
retains the exact inputs, certificate identities and actual execution scope.
The portable quick replay validates the supplied facets rather than
re-enumerating candidate planes: each listed simplex is checked to be a
genuine facet, and every ridge occurs in exactly two listed facets. The
nonempty listed set is therefore closed under facet adjacency; connectivity
of the full facet-adjacency graph implies that no facet is omitted.
Connectivity is a theorem used in this argument, not a graph computation
performed by that validator.
\end{proof}

\paragraph{Discovery and certification.}
The blocks were supplied with Claude's first substantive adversarial AI
review. The reviewer reports that $P_3$ was found by the same greedy
procedure described here; its three-dimensional run log was not retained.
The exploratory search repeatedly shuffled the integer points of
$[0,L]^d$ and greedily added points when a floating-point SciPy/Qhull test
accepted full dimension, extremality, simpliciality and hollowness. Retained
outputs were then checked exactly, including an interior half-lattice anchor;
the floating-point decisions are not proof inputs. The logs include 3571
restarts for $(d,L)=(4,3)$, 1377 for $(4,4)$ and 420 for $(5,3)$, with best
vertex counts 11, 11 and 16. In dimension six, 307 restarts at $L=2$ gave
16 vertices; two $L=3$ runs of 145 and 164 restarts gave 21 and 22.
For those two $L=3$ runs, the recorded seeds are 1094 (the script's default)
and 777; the second run had a 480-second budget. The other time budgets,
and whether explicit seed arguments were passed for the four- and
five-dimensional runs, were not recorded. The support retains the script,
histograms and documented parameters. Wall-clock limits mean that a seed
alone does not reproduce a restart count. This was not a complete or
pre-registered search. No search in dimension seven was performed. Neither optimality nor failure to find further
improvements is asserted. The theorem uses the certified outputs, not
negative search evidence.

Only the lower-bound witness $H(3)\ge7$ is needed here. A separate private
analysis extracts the candidate equality $H(3)=7$ from published
three-dimensional classification data; its sharpness argument is not an
input to this note. The block $P_3$ has eight lattice points and width two,
so it is included up to equivalence in the published small-three-polytope
enumeration \cite{BS}; no individual-object novelty is claimed.

\section{A denominator-two composition lemma}

Here is an explicit integer realization, followed by its interpretation
in the existing affine free-sum framework.

\begin{lemma}[Half-lattice composition]\label{lem:sum}
Let $P\subset\R^d$ and $Q\subset\R^e$ be hollow simplicial lattice polytopes,
where $d,e\ge1$, each with a strictly interior half-lattice point.
There is a hollow simplicial lattice $(d+e)$-polytope $R$ with
$|\vertset(P)|+|\vertset(Q)|$ vertices and a strictly interior half-lattice
point. Its facets correspond bijectively to pairs of factor facets.
\end{lemma}

Normalize each anchor by an integer translation and a unimodular map to
$a=(1/2,0,\ldots,0)$ or $b=(1/2,0,\ldots,0)$ in its respective space.
Indeed translate coordinates to zero or $1/2$, permute a half-integral
coordinate to the first, and subtract that coordinate from every other
half-integral coordinate. The coordinate operations are unimodular.

With coordinates $(r,p_2,\ldots,p_d,s,q_2,\ldots,q_e)$, define
\begin{align*}
 A(p)&=(p_1,p_2,\ldots,p_d,0,0,\ldots,0),\\
 B(q)&=(q_1,0,\ldots,0,1-2q_1,q_2,\ldots,q_e),\\
 R&=\conv\bigl(A(\vertset(P))\cup B(\vertset(Q))\bigr).
\end{align*}
These vertices are integral, and the common anchor is
$c=(1/2,0,\ldots,0)$.

\begin{proof}[Proof of Lemma~\ref{lem:sum}]
In centered coordinates take the real free sum
\[
 K=\conv\bigl(((P-a)\times\{0\})\cup(\{0\}\times(Q-b))\bigr).
\]
Both factors contain zero in their interiors. The invertible affine map
\[
 T(x,y)=(x_1+y_1+1/2,x_2,\ldots,x_d,-2y_1,y_2,\ldots,y_e)
\]
sends $K$ to $R$ and zero to $c$. Its linear part has determinant $-2$.
Consequently $R$ has dimension $d+e$ and $c\in\intr R$.

Every factor vertex survives: a functional uniquely exposing it has positive
maximum, because zero is interior, and extension by zero on the other block
still uniquely exposes it. The two embedded vertex sets are disjoint,
since the factor subspaces meet only at the interior origin.

For completeness consider a nonzero supporting functional $(f,g)$ of $K$.
Its maximum is positive. If exactly one block restriction vanishes, or the
two block maxima differ, its supporting face comes from only the block
with larger maximum. Such a face has dimension at most $d-1$ or $e-1$,
strictly below $d+e-1$. Otherwise the two block maxima are equal and
positive. The supporting face is the join of the two factor faces, and its
dimension is the sum of their dimensions plus one. It is a facet exactly
when both factor faces are facets. Conversely any two factor facets give
such a functional after scaling to equal positive maxima. Their $d+e$
vertices are affinely independent: applying one block functional, extended
by zero on the other block, to a putative affine dependence shows that its
coefficients sum to zero in that block. They then sum to zero in the other
block, and affine independence in each factor finishes the argument.
This proves the vertex count, facet bijection and simpliciality.

Suppose now that $z=(r,p_{\rm rest},s,q_{\rm rest})$ is an interior integer
point of $R$. Its inverse centered blocks are
\[
 x=(r-1/2+s/2,p_{\rm rest}),\qquad y=(-s/2,q_{\rm rest}).
\]
Projection of $\intr K$ lies in the interior of each centered factor:
the full projection is that factor and projection maps a neighborhood onto
a neighborhood. If $s$ is even, $x+a$ is an interior integer point of $P$.
If $s$ is odd, $y+b$ is an interior integer point of $Q$.
Both contradict hollowness. Finally $c$ is a half-lattice point, so the
construction can be repeated.
\end{proof}

\subsection{The affine lattice and the BJM framework}

Write $n=d+e$. In the normalized centered coordinates put
\[
 L=\Z^n+\Z(-a,b),\qquad M=(-a,0)+L,\qquad
 N=(\Z^d+\Z a)\times(\Z^e+\Z b).
\]
Then $N=L\cup M$, $T(M)=\Z^n$ and $T(L)=\Z^n+c$.
Thus $T$ restricts to a bijection from the affine coset $M$ onto the integer
lattice, while
\[
 T^{-1}(\Lambda^c)=N,\qquad \Lambda^c=\Z^n+\Z c.
\]
Equivalently $T(M)=\Z^n$ while $T(N)=\Lambda^c$: $M$ corresponds
to the integer lattice, not to the refined lattice.

Let $J=A(P)$, $J'=B(Q)$, and let $V_1,V_2$ be their direction spaces.
Beck--Jayawant--McAllister define an affine free sum at $c$ by the
complementarity condition
\[
 \Lambda^c=(\Lambda^c\cap V_1)\oplus(\Lambda^c\cap V_2)
 \quad\text{\cite[Section 5]{BJM}}.
\]
It holds here: $c,e_2,\ldots,e_d$ and
$w=(1/2,0,\ldots,0,-1,0,\ldots,0),e_{d+2},\ldots,e_n$ form a basis of
$\Lambda^c$, split between the two spaces. Their determinant has absolute
value $1/2$, the covolume of $\Lambda^c$. Thus $R$ is an affine
free sum in the sense of that definition. Compare \cite[Example 5.6]{BJM},
which already uses the intersection point $(1/2,0)$; its second segment has
nonintegral endpoints, so it is cited for the existing rational-anchor
framework rather than as this hollow lattice construction.

The hollow argument has the following coordinate-free form. Suppose two
relatively hollow lattice polytopes meet at a common relative-interior point
$c$ of \emph{exact denominator two}, meaning $2c\in\Z^n$ and
$c\notin\Z^n$, their direction spaces are complementary,
and the displayed lattice splitting holds. If an integer interior point
$z$ of their convex hull existed, decompose $z-c=x+y$ in that splitting.
Projection places $c+x$ and $c+y$ in the respective relative interiors.
If $c+x$ is integral, the first factor is not hollow. Otherwise
$c+x\in\Z^n+c$, since $\Lambda^c/\Z^n$ has order two; hence $x$ is integral
and $c+y=z-x$ is integral, contradicting hollowness of the second factor.
The embeddings above identify the factor integer affine lattices correctly.
This proves hollow preservation directly from the BJM lattice splitting;
it is not a new free-sum operation.

For two unit segments the construction produces
$(0,0),(1,0),(0,1),(1,-1)$, with interior anchor $(1/2,0)$.
Taking a segment as one factor gives a height-one half-anchor variant of
the related two-apex geometry used in the proof of
\cite[Lemma 3.6]{BHHS}. That proof uses apex projections $u,v\in P$
sharing no facet and a sufficiently large height. The general half-anchor
variant need not have its apex projections in $P$.

\subsection{Explicit facet certificates}

If normalized factor facets are $u\cdot p\le b_0$ and $v\cdot q\le c_0$,
put $B_0=2b_0-u_1>0$ and $C_0=2c_0-v_1>0$.
The corresponding facet of $R$ has integer inequality $n_0\cdot z\le\beta$,
where
\begin{align*}
 n_0&=(2C_0u_1,2C_0u_{\rm rest},C_0u_1-B_0v_1,2B_0v_{\rm rest}),\\
 \beta&=B_0C_0+C_0u_1.
\end{align*}
Substitution into the centered supporting inequalities proves the formula;
its doubled slack at $c$ is $2\beta-(n_0)_1=2B_0C_0>0$.
The facet bijection proves completeness of iterated facet lists without
requiring a census in each higher dimension.

\section{Iteration and the anchored extremal function}

\begin{proof}[Proof of Theorem~\ref{thm:bound}]
For $k\ge1$, combine $k$ copies of $P_6$ by Lemma~\ref{lem:sum}.
This gives dimension $6k$, $22k$ vertices and $242^k$ simplex facets.
For remainder $r=1$, add a unit segment; for $r=2$, add a unit square;
for $r=3,4,5$, add the corresponding block of Lemma~\ref{lem:blocks}.
For $k=0$, use the indicated remainder block by itself. When $r=0$ no
remainder factor is needed. Each positive-dimensional block is hollow,
simplicial and half-anchored, and its vertex count is $c_r$.
This proves the bound for every $d\ge1$.
The deficits $11r/3-c_r$ are
$0,5/3,10/3,4,11/3,7/3$, so their maximum is four and
$H(d)\ge11d/3-4$. Division by $d$ and passage to the liminf gives $11/3$.
\end{proof}

Define $h(d)$ to be the maximum vertex count among hollow simplicial lattice
$d$-polytopes with an interior half-lattice point, for $d\ge1$, and put
$h(0)=0$. The class is nonempty in every dimension by repeated segment
composition, and $h(d)\le H(d)\le2^d$ makes the maximum finite.

\begin{proposition}\label{prop:fekete}
For $d,e\ge1$, $h(d+e)\ge h(d)+h(e)$, and
\[
 \lim_{d\to\infty}\frac{h(d)}d
   =\sup_{m\ge1}\frac{h(m)}m\ \in\ [11/3,\infty].
\]
Here the interval includes an infinite limit.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:sum} to maximizing blocks. For fixed $m$, write
$d=qm+r$ with $0\le r<m$. Superadditivity, with the convention $h(0)=0$,
gives $h(d)\ge qh(m)+h(r)$. Dividing and taking the liminf gives at least
$h(m)/m$. Take the supremum in $m$; the reverse limsup inequality follows
from the definition of that supremum. Finally $h(6)\ge22$.
\end{proof}

This limit statement concerns $h$, not necessarily $H$. An unbounded ratio
$h(d)/d$ would imply superlinear lower growth for $H$; boundedness of that
ratio alone would not prove a linear upper bound for $H$.

\begin{lemma}[A sufficient anchor criterion]\label{lem:nonedge}
If two vertices of a simplicial polytope do not span an edge, their midpoint
is strictly interior. Thus every non-2-neighborly simplicial lattice polytope
has an interior half-lattice point.
\end{lemma}
\begin{proof}
If the midpoint lay on the boundary, a supporting functional attaining its
maximum there would attain the same maximum at both endpoints. They would
belong to a common facet. Every pair of vertices of a simplex facet spans
an edge of that facet, hence an edge of the polytope, a contradiction.
\end{proof}
The criterion is sufficient, not necessary. The hollow tetrahedron
$\conv(0,e_1,e_2,(1,1,2))$ has all vertex pairs as edges and nevertheless
contains $(1/2,1/2,1/2)$ strictly inside, with four barycentric coefficients
$1/4$. Consequently, if $h(d)<H(d)$ then every maximizing polytope for $H(d)$
is 2-neighborly, but the converse is not asserted.

\paragraph{Width one.}
Every full-dimensional simplicial lattice $d$-polytope of lattice width one
has at most $2d$ vertices; hollowness is not needed. Indeed, for an integer
functional of width one all vertices lie in the two proper faces at its
consecutive integer levels. Every proper face of a simplicial polytope is
a simplex and has at most $d$ vertices. Their two vertex sets cover all
vertices, proving the bound. Thus every displayed block with more than
$2d$ vertices has lattice width at least two.

\section{Scope, further extensions, and assurance}

\subsection{Scope and further directions}
The explicit blocks and their quantitative lower-bound application are the
contribution investigated here. The composition argument is a useful routine
consequence of an existing framework. Lattice-free coproducts and hollow
direct sums also occur in product affine lattices
\cite[Section 5]{AB}, \cite[Section 2]{CS}; Liu uses index-two coset counting
for a different Ehrhart-property question \cite[Theorem 6.4]{Liu}.
No exact antecedent for the present displayed lower bound was found in the
bounded source comparison, which is not a worldwide priority certification.
The source log records both required aiXiv checks and their coverage limits.
A separate bounded check of Balletti's published small-volume data
\cite{BalData,Bal} excludes any simplicial polytope with vertex-to-dimension
ratio at least $11/3$ in its complete ranges: dimension four through
normalized volume 24, dimension five through 20, and dimension six through
16. Vertex-count screens and exact nonsimpliciality certificates suffice;
no hollowness filter is needed. The report records all 60 source files,
1,540,051 records and the rejection certificates. This closes that specified
routine-extraction check, not overlap with every older catalogue or construction.

Neither the blocks nor the coefficient are asserted optimal. The construction
does not preserve affine general position: the vertices of each factor remain
in a proper affine subspace. The finite sequence of vertex counts does not
prove or predict a superlinear family. Determining the growth order of $H$
and comparing $h$ with $H$ remain open.

\subsection{Research standard, status and verification}
The \emph{AI Assisted Mathematical Research Public Release Standard} (AIM-R),
version 2.6 Accepted, is the author's own published research and verification
protocol \cite{AIMR}, not external accreditation. Theorem~\ref{thm:bound},
Lemmas~\ref{lem:blocks} and \ref{lem:sum}, Proposition~\ref{prop:fekete}
and Lemma~\ref{lem:nonedge}, together with the width-one remark, retain
candidate status.
Their support consists of conventional written proofs, complete exact
finite checks for the four specified inputs, independent integer-arithmetic
rechecking, and AI mathematical examination. The general deductions are
not formalized; no finite census proves their universal scope.
The matching report maps each principal claim to its input, proof and
verification route, identifies the carried review evidence and records the
checks affected by this preprint edition. Candidate release is distinct
from verification of every general argument at established status.

\subsection{AI assistance and actual human assessment}
Robert Barritz directed the research. Codex and Claude materially assisted
with construction, source comparison, exact computation, criticism and writing.
Claude (Anthropic) provided substantive adversarial AI review of the three
preceding private editions. Its first review supplied the stronger finite
blocks; later reviews reconstructed the proofs and recomputed finite inputs
and the published-data check. Separate checks confirmed the inputs and
addressed the findings. The reviewers disclosed prior exposure and the same
model family as the block finder; these reviews are not described as
fresh-context or independent-model audits. The report identifies their exact
scopes and the changes incorporated in this preprint. No human mathematical
examination is documented.

\subsection{Tools and computational resources}
\textbf{Tool and Computational Resource Disclosure.} Decisive finite checks
use exact integer arithmetic, complete subset enumeration and complete
coordinate-box tests. The independent implementation uses JavaScript BigInt;
the retained Python checks use standard-library integer and rational
arithmetic. Approximate hull routines were discovery tools, not proof
oracles. Decisive reproduction requires no accelerator, external AI service
or network access. The report records actual execution scope, trust base,
controls and measured costs.

\subsection{Reproducibility and supporting material}
The verification record is \nolinkurl{HOLLOW4_VERIFICATION_REPORT_V1_20261031.txt};
the associated archive is
\nolinkurl{HOLLOW4_SUPPORT_V1_20261031.zip}, entry guide
\nolinkurl{README.txt}. They supply all block coordinates, complete facet
certificates, exact checkers, source comparisons and reproduction commands.
No repository identifier has been assigned to this prepared preprint.

\subsection{Reuse and declarations}
The author's original text and code are offered under CC0 1.0.
Third-party material retains its original rights and attribution.
Actual material roles and the provenance of reviewer-provided inputs are
recorded in the support.

\subsection{Corrections}
Robert Barritz retains responsibility for edition and correction decisions.
Reports should identify the edition and affected statement and may be
submitted at \url{https://tally.so/r/XxVr7O}.
Earlier editions are preserved; substantive corrections are linked to the
affected edition under the protocol's correction process.

\appendix
\section{A six-dimensional 22-vertex block}\label{app:block}

The rows below are the vertices of $P_6$. Its anchor is
$a_6=(1/2,3/2,3/2,5/2,1,1)$.
\[
\begin{array}{rrrrrr@{\qquad}rrrrrr}
1&2&3&1&3&1 &0&1&3&1&0&0\\
1&1&2&2&0&3 &3&1&1&3&1&2\\
2&2&1&2&2&3 &2&0&3&1&0&1\\
2&0&0&2&1&3 &2&0&2&1&1&0\\
0&2&2&3&0&1 &1&2&2&2&1&3\\
1&2&2&2&3&0 &2&0&3&0&3&0\\
2&2&2&0&2&3 &1&1&3&1&2&2\\
1&3&0&3&2&3 &2&0&2&1&1&1\\
2&1&0&3&1&0 &2&1&2&1&2&2\\
2&2&1&1&3&2 &2&1&1&2&2&2\\
0&2&1&3&3&2 &1&2&2&2&2&1
\end{array}
\]
Each six-entry row segment is one vertex: the left block lists vertices
1--11 and the right block vertices 12--22. Exhaustive facet enumeration
gives 242 facets, each with six affinely independent vertices.
There are 30 lattice points in the polytope, all on its boundary;
all $4^6=4096$ box points were tested.
The minimum doubled anchor slack over primitive integer facet inequalities
is one. The full inequalities are retained in the support.


\begin{thebibliography}{99}\small\setlength{\itemsep}{2pt}
\bibitem{AD} S. Arun and T. Dillon, \emph{Hollow polytopes with many vertices},
Contributions to Discrete Mathematics \textbf{21}(2) (2026), 12--18.
\href{https://doi.org/10.55016/xmzk1740}{doi:10.55016/xmzk1740};
\href{https://arxiv.org/abs/2504.17530}{arXiv:2504.17530}.
\bibitem{AB} G. Averkov and A. Basu, \emph{Lifting properties of maximal
lattice-free polyhedra}, Mathematical Programming \textbf{154} (2015), 81--111.
\href{https://doi.org/10.1007/s10107-015-0865-6}{doi:10.1007/s10107-015-0865-6};
\href{https://arxiv.org/abs/1404.7421}{arXiv:1404.7421}.
\bibitem{BJM} M. Beck, P. Jayawant and T. B. McAllister,
\emph{Lattice-point generating functions for free sums of convex sets},
Journal of Combinatorial Theory, Series A \textbf{120} (2013), 1246--1262.
\href{https://doi.org/10.1016/j.jcta.2013.03.007}{doi:10.1016/j.jcta.2013.03.007};
\href{https://arxiv.org/abs/1207.0164v2}{arXiv:1207.0164v2}.
\bibitem{CS} G. Codenotti and F. Santos, \emph{Hollow polytopes of large width},
Proceedings of the American Mathematical Society \textbf{148} (2020), 835--850.
\href{https://doi.org/10.1090/proc/14721}{doi:10.1090/proc/14721};
\href{https://arxiv.org/abs/1812.00916v2}{arXiv:1812.00916v2}.
\bibitem{BHHS} M. Blanco, C. Haase, J. Hofmann and F. Santos,
\emph{The finiteness threshold width of lattice polytopes},
Transactions of the American Mathematical Society, Series B \textbf{8}
(2021), 399--419.
\href{https://doi.org/10.1090/btran/62}{doi:10.1090/btran/62};
\href{https://arxiv.org/abs/1607.00798v3}{arXiv:1607.00798v3}.
\bibitem{Liu} F. Liu, \emph{Ehrhart properties under operations on lattice
polytopes}, \href{https://arxiv.org/abs/2610.06338v2}{arXiv:2610.06338v2}
(16 October 2026).
\bibitem{BS} M. Blanco and F. Santos, \emph{Enumeration of lattice
3-polytopes by their number of lattice points}, Discrete \& Computational
Geometry \textbf{60}(3) (2018), 756--800.
\href{https://doi.org/10.1007/s00454-017-9932-5}{doi:10.1007/s00454-017-9932-5};
\href{https://arxiv.org/abs/1601.02577v3}{arXiv:1601.02577v3}.
\bibitem{Bal} G. Balletti, \emph{Enumeration of lattice polytopes by their
volume}, Discrete \& Computational Geometry \textbf{65} (2021), 1087--1122.
\href{https://doi.org/10.1007/s00454-020-00187-y}{doi:10.1007/s00454-020-00187-y};
\href{https://arxiv.org/abs/1811.03357}{arXiv:1811.03357}.
\bibitem{BalData} G. Balletti, \emph{Small lattice polytopes}, v1.0.0,
9 March 2020, published data archive.
\href{https://zenodo.org/records/7388010}{Zenodo record 7388010};
\href{https://github.com/gabrieleballetti/small-lattice-polytopes}{source repository}.
\bibitem{AIMR} R. Barritz, \emph{AI Assisted Mathematical Research Public
Release Standard (AIM-R)}, v2.6 Accepted, adopted 22 October 2026.
\href{https://doi.org/10.5281/zenodo.23575097}{doi:10.5281/zenodo.23575097}.
\end{thebibliography}
\end{document}